\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={Maximizing the hard-core occupancy fraction of cubic graphs of girth at least seven up to activity one},
  pdfauthor={Peter Graham}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\ind}[1]{\mathbf{1}_{#1}}

\title{Maximizing the hard-core occupancy fraction of cubic graphs of girth at least seven up to activity one}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 17, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every nonempty finite simple cubic graph $G$ on $n$ vertices of girth at least $7$ and every activity $\lambda \in (0,1]$, we prove that the hard-core occupancy fraction satisfies $\alpha_G(\lambda) \le \alpha_{H_{3,8}}(\lambda)$, where $H_{3,8}$ is the $30$-vertex Tutte--Coxeter graph.
Integrating gives $Z_G(\lambda)^{1/n} \le Z_{H_{3,8}}(\lambda)^{1/30}$ and $i(G)^{1/n} \le 476187^{1/30}$, settling the $(3,8)$ case of Perarnau and Perkins's Conjecture~1 and the $(0,1]$ restriction of their Conjecture~3 proposed by Cambie and Jooken after refuting it for $\lambda > 17$.
Building on Hughes's depth-three side-type transport, $5{,}195$-view reduction, and Lean-verified approximate bound, we sum over exterior independent sets and repay the remaining deficit through an exterior erasure and contact-insertion argument paired with an exact three-piece polynomial dual.
Verification consists of Lean-checked assembly plus Python-certified inequalities: Lean derives Theorem~1 from a graph-side interface (\texttt{Geometry K}) that is not built in Lean; Python certifies the finite view inequalities and catalog completeness; and the graph-side geometry, which enters Lean as a hypothesis, and the integration to Corollary~2 are proved by hand.

This work has not yet been reviewed by experts.
The proofs, computations, code, Lean formalization, and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip

\noindent\textit{MSC 2020:} 05C35, 05C69, 05C31, 82B20. \textit{arXiv subject:} math.CO.

\section{Introduction}

Local linear programming over bounded-radius neighborhoods proves sharp hard-core occupancy bounds for several classes of regular graphs, yet Hughes's depth-three certificates for cubic graphs of girth at least $7$---requiring a nonnegative slack per exterior set---leave a positive residual above the Tutte--Coxeter free energy.
We close this gap on $(0,1]$ without passing to depth four: requiring nonnegativity only after summing over exterior sets lets us compare distinct exterior configurations via arm-by-arm erasure and single- and double-contact deficit repayment.

Let $G = (V,E)$ be a finite simple graph on $n = |V| \ge 1$ vertices with independent-set family $\mathcal{I}(G)$.
For activity $\lambda > 0$, the independence polynomial is $Z_G(\lambda) = \sum_{I \in \mathcal{I}(G)} \lambda^{|I|}$, the expected occupancy numerator is $M_G(\lambda) = \lambda Z'_G(\lambda) = \sum_{I \in \mathcal{I}(G)} |I|\lambda^{|I|}$, the hard-core occupancy fraction is $\alpha_G(\lambda) = M_G(\lambda)/(n Z_G(\lambda))$, and $i(G) = Z_G(1)$ is the number of independent sets.
Let $T = H_{3,8}$ be the Tutte--Coxeter graph, defined as the bipartite incidence graph of the $15$ pairs of a $6$-element set and its $15$ partitions into three disjoint pairs.
It is a $30$-vertex cubic graph of girth $8$ with $i(T) = 476{,}187$.

\begin{theorem}\label{thm:main}
For every nonempty finite simple cubic graph $G$ of girth at least $7$ and every $\lambda \in (0,1]$,
\[
\alpha_G(\lambda) \le \alpha_{H_{3,8}}(\lambda),
\]
with equality when $G = H_{3,8}$.
\end{theorem}

\begin{corollary}\label{cor:count}
For every nonempty finite simple cubic graph $G$ on $n$ vertices of girth at least $7$ and every $\lambda \in (0,1]$,
\[
Z_G(\lambda)^{1/n} \le Z_{H_{3,8}}(\lambda)^{1/30}.
\]
In particular, $i(G)^{1/n} \le i(H_{3,8})^{1/30} = 476187^{1/30}$.
\end{corollary}

Davies, Jenssen, Perkins, and Roberts~\cite{DJPR17} introduced the occupancy-fraction linear programming method and proved $\alpha_G(\lambda) \le \alpha_{K_{d,d}}(\lambda)$ for all $d$-regular graphs and $\lambda > 0$; see Davies, Jenssen, and Perkins~\cite[Theorem~7 and Section~6]{DJP21} for a coefficient-wise strengthening of the Heawood bound for large $n$.
Perarnau and Perkins~\cite[Conjectures~1 and~3]{PP18} developed the local occupancy method for cubic graphs of prescribed girth, proved the sharp Heawood bound for girth at least $5$, conjectured that Moore graphs are extremal for $i(G)^{1/n}$ (Conjecture~1), and conjectured $\alpha_G(\lambda) \le \alpha_{H_{3,8}}(\lambda)$ for all cubic graphs of girth at least $7$ and $\lambda > 0$ (Conjecture~3).
Cambie and Jooken~\cite[Theorem~3.1 and Section~5]{CJ26} refuted Conjecture~3 for $\lambda > 17$ via a $38$-vertex cubic graph of girth at least $7$, and proposed proving $\alpha_G(\lambda) \le \alpha_{H_{3,8}}(\lambda)$ on $(0,1]$ to settle Conjecture~1 for $H_{3,8}$.
Theorem~\ref{thm:main} establishes this $(0,1]$ restriction, and Corollary~\ref{cor:count} settles the $(d,g) = (3,8)$ case of Conjecture~1.
Nasser~\cite{Nasser26} has argued that the universal even-girth form of Conjecture~1 fails for degree-$10$ Moore graphs of girth $6$; this does not affect the $(3,8)$ case.
Our calculation gives no upper bound for $\lambda > 1$.

In AI-assisted work, Hughes~\cite[Lemma~6 and Section~3.2]{Hughes26} used the depth-three oriented-edge side-type transport, the unnormalized per-exterior-set local inequality, and the reduction to $5{,}195$ symmetry orbits of girth-$7$ views $(F,E)$, proving with integer Bernstein certificates and a Lean~4 formalization that
\[
\frac{1}{n}\log i(G) \le \frac{1}{30}\log 476187 + 0.000008586237239455637230
\]
for cubic graphs of girth at least $7$, leaving the exact Tutte--Coxeter bound open.
Building on Hughes's side-type transport and view reduction, what is new here is summing over exterior sets and repaying the $(L,\varnothing)$ deficit by erasure and contact insertion, paired with an exact three-piece polynomial dual.
Verification consists of Lean-checked assembly plus Python-certified inequalities: Lean derives Theorem~\ref{thm:main} from a graph-side interface (\texttt{Geometry K}) that is not built in Lean; Python certifies the finite view inequalities and catalog completeness; and the graph-side geometry, which enters Lean as a hypothesis, and the integration to Corollary~\ref{cor:count} are proved by hand (Section~\ref{sec:verify}).

\paragraph{Proof overview.}
Theorem~\ref{thm:main} reduces to $\Delta(\lambda) = n Z_G(\lambda) M_T(\lambda) - 30 Z_T(\lambda) M_G(\lambda) \ge 0$.
At girth at least $7$, every radius-$3$ ball $B_3(v)$ is a $22$-vertex rooted tree plus cross-arm leaf chords, and an antisymmetric edge transport $\phi(v,u;I)$ depending on the two depth-$2$ binary trees facing away from $vu$ lies inside $B_3(v) \cap B_3(u)$.
As in Hughes's reduction, summing $\lambda^{|J|}$ inside $B_3(v)$ for each exterior independent set $S \in \mathcal{I}(G - B_3(v))$ yields a local polynomial $H(F,E)$ whose $\lambda^{|S|}$-weighted sum cancels $\phi$ to give a positive multiple of $\Delta(\lambda)$ (Section~\ref{sec:local}).
Because no conditional partition function divides $\lambda^{|S|}$, adding an arm-level penalty $g(N_{11} - D N_{22})$ can only decrease each root sum by an exterior erasure bound.
The slack $R(F,E)$ is certified nonnegative on all $5{,}194$ view orbits except $(L,\varnothing)$, where $H = 0$ and $R = -3gD$.
Chorded balls avoid $(L,\varnothing)$, saturated chordless balls have $H = 0$ identically, and unsaturated chordless balls have single or double contacts whose disjoint insertion images repay $-3gD$ (Section~\ref{sec:exterior}).
Section~\ref{sec:catalog} establishes completeness of the $5{,}195$-orbit catalog and $64$ saturated completions.

\section{Local decomposition and polynomial certificates}\label{sec:local}

Throughout the proof we write $x = \lambda \in (0,1]$.
In $T = H_{3,8}$, each of the $15$ pairs of a $6$-element set belongs to the $3$ matchings of its $4$-element complement, and each of the $15$ partitions contains $3$ pairs, so $T$ is a bipartite $3$-regular graph on $30$ vertices.
Two distinct pairs belong together to at most one partition (excluding $4$-cycles), and the three pairs on a $6$-cycle would be pairwise disjoint, hence form one partition, which would have to be all three partitions of the cycle (excluding $6$-cycles).
Being bipartite, $T$ has girth at least $8$ (in fact $8$), so $T$ is admissible and attains equality.
Summing over all $2^{15}$ subsets of pairs with a factor $1+x$ for each untouched partition gives
\begin{align*}
Z_T(x) &= 1 + 30x + 390x^2 + 2890x^3 + 13515x^4 + 41736x^5 + 86610x^6 + 120690x^7 \\
&\quad + 111225x^8 + 66090x^9 + 24948x^{10} + 6420x^{11} + 1370x^{12} + 240x^{13} + 30x^{14} + 2x^{15},
\end{align*}
agreeing with Cambie and Jooken, with $Z_T(1) = 476{,}187$.
Since $Z_G(x)$ and $Z_T(x)$ have constant term $1$ and nonnegative coefficients, both are positive on $(0,1]$, so $\alpha_G(x) \le \alpha_T(x)$ is equivalent to
\begin{equation}\label{eq:delta}
\Delta(x) := n Z_G(x) M_T(x) - 30 Z_T(x) M_G(x) \ge 0, \qquad 0 < x \le 1.
\end{equation}

We cover $(0,1]$ by three pieces with endpoints $0, 11, 12, 132$ in units of $1/132$, namely $(0, 11/132]$, $[11/132, 12/132]$, and $[12/132, 1]$.
Each piece specifies $18$ integer polynomials: $A(x)$, fifteen entries $\phi_{r,s}(x)$ ($r < s$ in $\{0,1,2,5,6,10\}$), $g(x)$, and $B(x)$, satisfying
\begin{equation}\label{eq:norm}
30 Z_T(x) A(x) = B(x) M_T(x), \qquad B(x) > 0 \text{ (for } x > 0\text{)}, \qquad g(x) \ge 0.
\end{equation}

Fix a nonempty finite simple cubic graph $G$ of girth at least $7$ and a root $v \in V(G)$.
The induced ball $B_3(v)$ to distance $3$ has the $22$ vertices of a regular rooted tree $T_3$: root $v$, three children, six grandchildren (parents of leaves), and twelve leaves $L(v)$.
Any repeated vertex or extra edge incident to an inner vertex (distance at most $2$ from $v$) would close a cycle of length at most $6$.
Only chords between leaves of distinct depth-$1$ branches (\emph{arms}) can occur, since two leaves in one arm have tree distance at most $4$.

Following Hughes's depth-$3$ oriented-edge side-type transport, consider for an oriented edge $vu$ and an independent set $I \in \mathcal{I}(G)$ the two depth-$2$ binary trees facing away from $vu$ (rooted at $v$ away from $u$, and at $u$ away from $v$).
By girth at least $7$, both are disjoint induced trees contained in $B_3(v) \cap B_3(u)$.
On either side, require the initial vertex and its two children in that binary tree to be unoccupied in $I$; if either side fails, set $\phi(v,u;I) = 0$.
Otherwise let $0 \le i \le j \le 2$ be the sorted counts of occupied grandchildren under those two children, and encode that side by $4i+j \in \{0,1,2,5,6,10\}$. This encoding indexes the same six sorted pairs and $15$ ordered pairs as Hughes's $\{0,\ldots,5\}$ coding, although our side statistic (occupied grandchildren, with the vacancy condition) differs from his count of unblocked depth-$2$ children.
With codes $c_v$ and $c_u$ on the $v$-side and $u$-side, set $\phi(v,u;I) = 0$ if $c_v = c_u$, $\phi_{c_v,c_u}(x)$ if $c_v < c_u$, and $-\phi_{c_u,c_v}(x)$ if $c_v > c_u$.
Then $\phi(v,u;I) = -\phi(u,v;I)$ for every oriented edge $vu$ and every $I$, even when leaf chords are present, and $\phi(v,u;I)$ depends only on $I \cap B_3(v)$.

Fix an exterior independent set $S \in \mathcal{I}(G - B_3(v))$.
Let $F = F(v,S) \subseteq L(v)$ be the \emph{free mask} of leaves with no neighbor in $S$, and let $E = E(v,S)$ be the set of leaf chords of $G[B_3(v)]$ induced on $F$.
Write $\mathcal{J}(F,E)$ for the independent sets $J$ in the remaining ball (all $10$ inner vertices and $F$, with the tree edges and chords $E$), and define
\begin{equation}\label{eq:H}
H(F,E) = \sum_{J \in \mathcal{J}(F,E)} x^{|J|} \left(3A - 3B\,\ind{v \in J} + \sum_{u \sim v} \phi(v,u;J)\right).
\end{equation}
The following identity is the equality form of Hughes's mass-transport lemma (his Lemma~6).

\begin{lemma}[Unnormalized transport identity]\label{lem:transport}
Under~\eqref{eq:norm},
\[
\sum_{v \in V(G)} \sum_{S \in \mathcal{I}(G - B_3(v))} x^{|S|} H\bigl(F(v,S), E(v,S)\bigr)
= 3\bigl(n A Z_G - B M_G\bigr)
= \frac{B}{10 Z_T}\,\Delta.
\]
\end{lemma}

\begin{proof}
For each root $v$, every $I \in \mathcal{I}(G)$ decomposes uniquely as $I = S \sqcup J$ with $S = I \setminus B_3(v) \in \mathcal{I}(G - B_3(v))$ and $J = I \cap B_3(v) \in \mathcal{J}(F(v,S), E(v,S))$, with $|I| = |S| + |J|$.
Thus the left-hand side equals
\[
\sum_{v \in V(G)} \sum_{I \in \mathcal{I}(G)} x^{|I|} \left(3A - 3B\,\ind{v \in I} + \sum_{u \sim v} \phi(v,u;I)\right).
\]
For each $I$, the transport terms cancel in opposite pairs $\phi(v,u;I) + \phi(u,v;I) = 0$.
Summing $3A - 3B\,\ind{v \in I}$ over $v$ gives $3(n A Z_G - B M_G)$, which equals $B\Delta/(10 Z_T)$ by~\eqref{eq:norm}.
\end{proof}

Instead of requiring $H(F,E) \ge 0$ separately for each exterior set $S$, we keep the sum over $S \in \mathcal{I}(G - B_3(v))$ intact and use the fact that no conditional partition function divides $x^{|S|}$ in Lemma~\ref{lem:transport}.
Classify each arm of $T_3$ by the sorted pair $(k_1,k_2)$ ($0 \le k_1 \le k_2 \le 2$) of counts of free leaves in $F$ under its two parents.
Let $N_{11}(F)$ and $N_{22}(F)$ be the numbers of arms of types $(1,1)$ and $(2,2)$, set $D = 4(2x+x^2)^2$, and define the corrected local slack
\begin{equation}\label{eq:R}
R(F,E) = H(F,E) + g N_{11}(F) - g D N_{22}(F).
\end{equation}
Call a chordless root $v$ \emph{saturated} if all $24$ external incidences from $L(v)$ go to multiplicity-$3$ contacts (Section~\ref{sec:exterior}).
Let $R_1$ and $R_2$ denote $R(F,\varnothing)$ on the chordless views with one unavailable leaf and with two unavailable leaves in distinct arms, respectively.
On each of the three pieces $[l,r]/132$, the finite verification (Section~\ref{sec:verify}) certifies~\eqref{eq:norm} together with:
\begin{enumerate}
\item[(P1)] For every admissible view $(F,E) \ne (L,\varnothing)$, $R(F,E) \ge 0$.
\item[(P2)] For every free mask $F$ of a saturated chordless root, $H(F,\varnothing) = 0$; in particular, $H(L,\varnothing) = 0$ and $R(L,\varnothing) = -3gD$.
\item[(P3)] For $(a,b) \in \{(3,0), (1,1), (0,2)\}$, $a x R_1 + b x(1+x) R_2 - 3gD(1+x)^2 \ge 0$.
\end{enumerate}

Each polynomial inequality $P(x) \ge 0$ of degree at most $d$ on $[l,r]/132$ is certified in exact integer arithmetic by verifying the sufficient condition $b_k \ge 0$ for all $k$ in
\begin{equation}\label{eq:homog}
Q(t) = \bigl(132(1+t)\bigr)^d P\!\left(\frac{l + rt}{132(1+t)}\right) = \sum_{k=0}^d b_k t^k.
\end{equation}
As $t$ runs over $[0,\infty)$, $(l+rt)/(132(1+t))$ sweeps $[l/132, r/132)$, with $t = 0$ giving $l/132$ and $b_d = 132^d P(r/132)$ giving $r/132$.
For $B$, testing $b_k \ge 0$ for all $k$, with $b_d > 0$ (and $b_0 > 0$ when $l > 0$), proves $B(x) > 0$ throughout $(0,1]$ without rounding or discretization.

\section{Exterior erasure and deficit repayment}\label{sec:exterior}

A vertex in $V(G) \setminus B_3(v)$ adjacent to at least one leaf in $L(v)$ is a \emph{contact} of $B_3(v)$, and its number of neighbors in $L(v)$ is its \emph{multiplicity} ($1$, $2$, or $3$).
By girth at least $7$, no contact can meet two leaves of the same arm (their tree distance is at most $4$, which would give a cycle of length at most $6$).

\begin{lemma}[Arm-by-arm exterior erasure]\label{lem:erasure}
Fix $v \in V(G)$ and $x \in (0,1]$ with $g(x) \ge 0$. Then
\[
\sum_{S \in \mathcal{I}(G - B_3(v))} x^{|S|} \bigl(g N_{11}(F(v,S)) - g D N_{22}(F(v,S))\bigr) \le 0,
\]
and consequently $\sum_{S} x^{|S|} H(F(v,S), E(v,S)) \ge \sum_{S} x^{|S|} R(F(v,S), E(v,S))$.
\end{lemma}

\begin{proof}
Fix one arm of $B_3(v)$, and let $\mathcal{S}_{11}, \mathcal{S}_{22} \subseteq \mathcal{I}(G - B_3(v))$ be the configurations giving arm types $(1,1)$ and $(2,2)$ in this arm.
For each $S \in \mathcal{S}_{11}$, let $\Psi(S)$ delete from $S$ all occupied contacts of this arm; then $\Psi(S) \in \mathcal{S}_{22}$ is independent, while the other arms may change arbitrarily.

Fix an image $S' \in \mathcal{S}_{22}$.
For any preimage $S \in \Psi^{-1}(S')$, there are $4$ choices for which leaf under each of the arm's two parents was blocked.
For each blocked leaf, the deleted set is a nonempty subset of its at most $2$ exterior contacts.
Because no contact meets two leaves of the same arm, these two deleted subsets are disjoint and together with $S'$ reconstruct $S$.
Ignoring incompatibilities among added vertices only increases the weight sum, giving weight at most $2x + x^2$ per blocked leaf and hence
\[
\sum_{S \in \Psi^{-1}(S')} x^{|S|} \le 4(2x + x^2)^2 x^{|S'|} = D x^{|S'|}.
\]
Summing over $S' \in \mathcal{S}_{22}$, then over the three arms, and multiplying by $g \ge 0$ proves the first inequality; the second follows from~\eqref{eq:R}.
\end{proof}

\begin{lemma}[Rootwise nonnegativity]\label{lem:root}
Under~\eqref{eq:norm} and \textnormal{(P1)--(P3)}, every root $v \in V(G)$ satisfies
\[
\sum_{S \in \mathcal{I}(G - B_3(v))} x^{|S|} H\bigl(F(v,S), E(v,S)\bigr) \ge 0.
\]
\end{lemma}

\begin{proof}
We consider three cases for $G[B_3(v)]$.

\emph{Case 1: $G[B_3(v)]$ has at least one leaf chord.}
For $F(v,S) = L(v)$, every leaf chord survives in $E(v,S)$, so $(L,\varnothing)$ never occurs.
Hence $R(F(v,S), E(v,S)) \ge 0$ for every $S$ by (P1), and Lemma~\ref{lem:erasure} gives the result.

\emph{Case 2: $G[B_3(v)]$ is chordless and $v$ is saturated.}
The $24$ external incidences from $L(v)$ go to $8$ contacts of multiplicity $3$.
Each triple meets one leaf per arm and exhausts its contact's degree $3$, so any exterior independent set $S$ blocks the union of a subset of these $8$ triples.
By (P2), $H(F(v,S), \varnothing) = 0$ term by term, so the sum is $0$ with no correction applied.

\emph{Case 3: $G[B_3(v)]$ is chordless and $v$ is unsaturated.}
With $a_0$ single, $b_0$ double, and $c_0$ triple contacts, $a_0 + 2b_0 = 24 - 3c_0$ is positive and divisible by $3$.
Hence we can choose a subset of $a$ single and $b$ double contacts, all distinct, with $(a,b) \in \{(3,0), (1,1), (0,2)\}$ (taking $(3,0)$ if $b_0 = 0$, $(1,1)$ if $b_0 = 1$, and $(0,2)$ if $b_0 \ge 2$).

Let $\mathcal{S}_0$ be the set of $S \in \mathcal{I}(G - B_3(v))$ occupying no contact (equivalently, $F(v,S) = L(v)$), and set $W = \sum_{S \in \mathcal{S}_0} x^{|S|}$.
For each chosen contact $y$ of multiplicity $k \in \{1,2\}$ and each $S \in \mathcal{S}_0$, set $\Phi_y(S) = (S \setminus N_G(y)) \cup \{y\}$.
Each image lies in $\mathcal{E}_y = \{S' \in \mathcal{I}(G - B_3(v)) : S' \text{ occupies } y \text{ and no other contact}\}$; these sets $\mathcal{E}_y$ are pairwise disjoint and disjoint from $\mathcal{S}_0$.
For any $S' \in \mathcal{E}_y$, any preimage $S \in \Phi_y^{-1}(S')$ differs from $S' \setminus \{y\}$ only on the at most $3 - k$ exterior neighbors of $y$ (even if two contacts are adjacent), so
\[
\sum_{S \in \Phi_y^{-1}(S')} x^{|S|} \le \frac{(1+x)^{3-k}}{x}\, x^{|S'|},
\qquad\text{whence}\qquad
\sum_{S' \in \mathcal{E}_y} x^{|S'|} \ge \frac{x}{(1+x)^{3-k}}\, W.
\]
A single contact ($k = 1$) gives corrected slack $R_1 \ge 0$; a double contact ($k = 2$) blocks leaves in distinct arms and gives corrected slack $R_2 \ge 0$.
All remaining terms have $R \ge 0$ by (P1), while $\mathcal{S}_0$ contributes $-3gD W$ by (P2).
By (P3),
\[
\sum_{S \in \mathcal{I}(G - B_3(v))} x^{|S|} R\bigl(F(v,S), \varnothing\bigr)
\ge W\left(a\frac{x R_1}{(1+x)^2} + b\frac{x R_2}{1+x} - 3gD\right) \ge 0,
\]
and Lemma~\ref{lem:erasure} finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:count}]
For any $x \in (0,1]$, select a piece containing $x$.
Summing Lemma~\ref{lem:root} over all $v \in V(G)$ and applying Lemma~\ref{lem:transport} gives $\frac{B(x)}{10 Z_T(x)} \Delta(x) \ge 0$.
Since $B(x) > 0$ and $Z_T(x) > 0$, we obtain $\Delta(x) \ge 0$, proving Theorem~\ref{thm:main}.
For Corollary~\ref{cor:count}, $\frac{d}{dx}\bigl(\frac{1}{n}\log Z_G(x)\bigr) = \frac{\alpha_G(x)}{x}$ has finite limit $1$ as $x \to 0^+$ and $\log Z_G(0) = \log Z_T(0) = 0$.
Integrating $\frac{\alpha_G(x)}{x} \le \frac{\alpha_T(x)}{x}$ from $0$ to $\lambda \in (0,1]$ yields $Z_G(\lambda)^{1/n} \le Z_T(\lambda)^{1/30}$, and setting $\lambda = 1$ gives $i(G)^{1/n} \le 476187^{1/30}$.
\end{proof}

\section{Catalog completeness and saturated completions}\label{sec:catalog}

Number the leaves of $T_3$ as $L = \{0,\ldots,11\}$ so that leaf $i$ has parent $\lfloor i/2 \rfloor$ and arm $\lfloor i/4 \rfloor$.
An \emph{admissible view} is a pair $(F,E)$ with $F \subseteq L$ and $E$ a set of unordered pairs of distinct vertices in $F$ such that $T_3 \cup E$ (retaining $L \setminus F$ fixed vacant) has leaf chord degree at most $2$ and girth at least $7$.
Every actual pair $(F(v,S), E(v,S))$ is admissible: deleting chords touching blocked leaves never shortens distances or increases chord degrees, and a fixed vacancy imposes no spin constraint on its neighbors.

Let $P = \operatorname{Aut}(T_3)$ be the induced permutation group on $L$, permuting the $3$ arms ($6$ ways), swapping parents within each arm ($2^3$ ways), and swapping leaves at each parent ($2^6$ ways), so $|P| = 6 \cdot 2^3 \cdot 2^6 = 3{,}072$.
Because root occupancy, $N_{11}$, $N_{22}$, weights, and sorted grandchild codes are $P$-invariant, $H(F,E)$ and $R(F,E)$ descend to $P$-orbits of $(F,E)$.
For masks alone, the sorted arm profiles give $\binom{6+3-1}{3} = 56$ orbits.

\begin{lemma}[Orbit completeness by augmentation]\label{lem:augment}
Let $\Gamma \le P$ be either $P$ or the stabilizer $P_F$ of a mask $F \subseteq L$.
Starting from $E = \varnothing$ and retaining one representative per new $\Gamma$-orbit, if from each retained chord set $E$ we test every eligible chord $ij$ (with endpoints in $L$, or in $F$ when $\Gamma = P_F$) having spare chord degree at both ends and distance at least $6$ in $T_3 \cup E$, then every legal chord set is reached up to $\Gamma$-equivalence.
\end{lemma}

\begin{proof}
Adding $ij$ preserves girth at least $7$ if and only if the current distance between $i$ and $j$ is at least $6$, because every new cycle consists of $ij$ and an existing path.
Both eligibility tests are $\Gamma$-invariant, and termination follows from total chord degree at most $24$.
We induct on $|E|$, the base $E = \varnothing$ being immediate.
For any legal $E$ of size $m+1$, deleting any $e \in E$ leaves a legal set of size $m$, carried by some $\gamma \in \Gamma$ to a retained set $\gamma(E \setminus \{e\})$.
Because every eligible chord is tried there without label restriction, $\gamma(e)$ is tested, reaching the $\Gamma$-orbit of $E$.
\end{proof}

Two independent enumerations implement Lemma~\ref{lem:augment} in opposite orders (chords first via $602$ chord orbits, and masks first via $56$ mask orbits) and verify exact bijection across all $5{,}195$ simultaneous orbits ($56$ chordless and $5{,}139$ chorded); two independent enumerations also find all $64$ labeled girth-$7$ saturated completions of $T_3$ by $8$ triple contacts, yielding $13$ free-mask orbits on which $H = 0$ (details in Appendix~\ref{app:details}).
No uniqueness theorem for $(3,8)$-cages is required.

\section{Verification and reproducibility}\label{sec:verify}

The verification status is Lean-checked assembly plus Python-certified inequalities; Theorem~\ref{thm:main} is not an unconditional Lean proof: Lean derives the cleared inequality $\Delta(x) \ge 0$ (without equality) conditionally on the graph-side interface \texttt{Geometry K}; Python certifies the finite view inequalities and catalog completeness; the bridge from an arbitrary graph to \texttt{Geometry K} and the integration to Corollary~\ref{cor:count} are proved on paper.
All checkers, certificates, and Lean modules accompany the release.

\paragraph{Python-certified inequalities.}
Two independent Python standard-library checkers (\texttt{check.py} and \texttt{audit.py}, with assertions enabled and exact integer arithmetic) certify \texttt{dual.json} on $[0,11]/132$, $[11,12]/132$, and $[12,132]/132$ via opposite enumeration orders, independent $H(F,E)$ evaluations (Appendix~\ref{app:details}), and separate implementations of~\eqref{eq:homog} (Taylor shift with binomial homogenization versus homogeneous Horner evaluation).
Both certify~\eqref{eq:norm}, (P1) on $5{,}194$ views ($50$, $41$, $54$ identically zero ordinary slacks by piece), (P2) on $64$ saturated completions ($13$ mask types), and all nine (P3) payments; across the suite, three negative corruption tests confirm rejection of a perturbed transport constant (both checkers) and an omitted orbit (\texttt{audit.py}).
An orbit--stabilizer check (\texttt{enum.c}, \texttt{orbits.py}) counts all $1{,}395{,}041$ labeled legal chord sets by depth-first search (breadth-first distance checks) and $11{,}171{,}072$ labeled views by summing powers of two over free non-endpoints, then forms all $5{,}195$ orbits, checks legality and distinctness, and matches the orbit-size sum.
An end-to-end control (\texttt{e2e.py}) evaluates $\phi$ directly on the $24$-vertex McGee $(3,7)$-cage ($34{,}305$ independent sets) and $H_{3,8}$ ($476{,}187$ independent sets) at $40$ exact rational points per piece, confirming exact transport cancellation, nonnegative per-root sums on McGee, and zero per-root sums on $H_{3,8}$.
A splice probe (\texttt{splice.py}) confirms reversal at $\lambda = 17$ and none on $[0,1]$ for Cambie and Jooken's $38$-vertex graph, and zero reversals on $(0,1]$ across $1$-cut and $2$-cut $60$-vertex splices of $T$.
The standard suite takes about one minute of single-core CPU time (plus about one and a half minutes for the optional orbit--stabilizer and end-to-end controls).

\paragraph{Lean-checked assembly.}
The Lean~4 modules (checked in Lean~4.34.0 using only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) prove outright:
\begin{itemize}
\item \texttt{Cage.tutteCoxeter} and \texttt{Cage.distribution} (\texttt{Cage.lean}, \texttt{Distribution.lean}): the explicit $30$-vertex graph satisfies \texttt{Graph 30} and its independent-set size distribution equals \texttt{tc} (via $988$ deletion steps emitted by \texttt{cage.py});
\item \texttt{Cage.Interval.sign} and \texttt{strict\_sign} (\texttt{Signs.lean}): soundness of~\eqref{eq:homog} over any ordered field $K$;
\item \texttt{Cage.Interval.z\_positive} (\texttt{Polynomial.lean}) and \texttt{Cage.Interval.scalar\_tests} (\texttt{Polynomial.lean}, \texttt{Tables.lean}): $Z_T(x) > 0$ on $x > 0$, the three pieces cover $(0,1]$, and on the active piece $30 Z_T A = B M_T$, $B > 0$, $g \ge 0$, $R_1 \ge 0$, $R_2 \ge 0$, and the payment inequalities of (P3) hold (for scalar polynomials $R_1, R_2$ emitted by \texttt{intervals.py});
\item \texttt{Cage.Transport.transport} (\texttt{Transport.lean}): antisymmetric edge-transport cancellation and the scaling identity;
\item \texttt{Cage.erasureBound}, \texttt{Cage.singleBound}, and \texttt{Cage.doubleBound} (\texttt{Fibre.lean}): weighted fiber inequalities from abstract \texttt{Coding} structures.
\end{itemize}
From these, \texttt{Cage.main\_of\_inputs} (\texttt{Main.lean}) and \texttt{Cage.main\_of\_geometry} (\texttt{Assembly.lean}) prove \texttt{Cage.Claim K} ($\Delta(x) \ge 0$ for all $n > 0$, $G : \texttt{Graph } n$, and $0 < x \le 1$) \emph{conditionally} on an instance of \texttt{Geometry K} (or \texttt{Inputs K}).

No instance of \texttt{Geometry K} is built in Lean.
The remaining steps outside Lean fall into two groups:
\begin{itemize}
\item \emph{Certified in Python only:} (i) nonnegativity of $R(F,E)$ on the $5{,}194$ non-exceptional views, the $13$ saturated equalities $H = 0$, and associating the scalar polynomials $R_1, R_2$ in \texttt{Tables.lean} with their views; and (ii) finite verification of the $5{,}195$-orbit catalog and $64$ saturated completions (confirming the enumeration argument of Section~\ref{sec:catalog}).
\item \emph{Proved on paper only:} (iii) the graph-side bridge constructing \texttt{Geometry K} from an arbitrary \texttt{Graph n} (supplying \texttt{rows}, \texttt{localData}, and \texttt{expansion}: the tree embedding of $B_3(v)$, regrouping global independent sets into rows, \texttt{matchesView} matching local slacks to certified polynomials, and concrete \texttt{Coding} injections for erasure and contact insertion; proved in Sections~\ref{sec:local}--\ref{sec:catalog} and only spot-checked end to end on two graphs by \texttt{e2e.py}); and (iv) the integration step from Theorem~\ref{thm:main} to Corollary~\ref{cor:count} (proved in Section~\ref{sec:exterior}).
\end{itemize}

\begin{appendices}
\section{Enumeration details and dual polynomial bases}\label{app:details}

\paragraph{Opposite-order view enumerations.}
In \texttt{check.py} (chords first), Lemma~\ref{lem:augment} runs with $\Gamma = P$ on the $48$ cross-arm leaf pairs, using the minimum edge bitset over $P$ as orbit key and updating leaf distances upon adding $ij$ via
\[
d'(a,b) = \min\bigl\{d(a,b),\, d(a,i)+1+d(j,b),\, d(a,j)+1+d(i,b)\bigr\},
\]
which holds because every shortest path is simple (using $ij$ at most once) and each candidate is realized by a walk.
This produces $602$ chord orbits; for each retained $E$, enumerating subsets of the non-endpoints (adding all endpoints of $E$ to obtain $F$) modulo the stabilizer $P_E = \{p \in P : pE = E\}$ gives $5{,}195$ orbits ($56$ chordless and $5{,}139$ chorded).
In \texttt{audit.py} (masks first), reducing all $2^{12}$ masks modulo $P$ yields $56$ representatives $F$, and Lemma~\ref{lem:augment} runs with $\Gamma = P_F$ via direct breadth-first reachability in the $22$-vertex graph $T_3 \cup E$, again yielding $5{,}195$ orbits.
Mapping both catalogs to a common canonical form (minimizing the representative mask and sorted edge image over the coset of permutations sending $F$ to its mask representative) verifies an exact bijection.

\paragraph{Saturated completions.}
Label the arms $A, B, C$.
In \texttt{check.py}, the two triples through each $A$-leaf must use distinct $B$-parents and distinct $C$-parents (else a $4$- or $6$-cycle), and for each $B$- or $C$-parent, siblings in $A$ must use distinct leaves in that parent.
This leaves $16^3$ choices for the sibling bijections and four $B$-to-$C$ parent pairings; rejecting pairs of triples sharing a leaf and a parent elsewhere and rejecting three pairwise intersecting triples (a common leaf to all three is impossible by degree) leaves $64$ labeled completions.
In \texttt{audit.py}, direct backtracking on $T_3$ repeatedly takes the first unfinished leaf $i$ and installs triples $\{i,j,k\}$ ($i < j < k$) whose three pairwise distances are at least $5$ (necessary and sufficient to avoid cycles of length at most $6$).
When two triples are needed at $i$, they are inserted in lexicographic order; if an earlier filled leaf already supplied the first triple at $i$, that triple is automatically lexicographically smaller, so no extension is lost.
This likewise yields $64$ labeled completions and $13$ free-mask orbits across all $2^8$ subsets of triples.

\paragraph{Independent evaluation of $H(F,E)$.}
For each occupied leaf mask (modulo $P$), \texttt{check.py} exhausts all $2^{10} = 1{,}024$ inner spin assignments directly.
Independently, \texttt{audit.py} evaluates closed-form branch generating functions: if $b_i$ parents in arm $i$ have both leaves unoccupied, the root-occupied inner mass is $x(1+x)^{\sum b_i}$ and the root-unoccupied mass is $\prod_i((1+x)^{b_i} + x)$, while transport terms sum over parent choices in the other two arms; each leaf chord $ij \in E$ is resolved recursively by inclusion-exclusion (deleting $i$, plus deleting $j$, minus deleting both).

\paragraph{Reconstructing the dual polynomials.}
Although the checkers test \texttt{dual.json} directly without any optimizer or rank claim, the three pieces can be reproduced from Table~\ref{tab:bases}.
Number leaves $0,\ldots,11$ in tree order and cross-arm pairs from $0$ lexicographically; each view is a decimal free mask and list of pair indices.
Imposing $H = 0$ on the $13$ saturated mask types together with the four additional tight conditions yields a homogeneous $17 \times 18$ system over $\mathbb{Q}(x)$ in $(A, \phi_{r,s}, g, B)$; clearing denominators, canceling the common polynomial factor, and choosing the sign with $B > 0$ recovers \texttt{dual.json}.

\begin{table}[ht]
\centering
\caption{Tight rows determining the three polynomial pieces in units of $1/132$.}
\label{tab:bases}
\begin{tabular}{ll}
\toprule
Piece endpoints ($1/132$) & Additional tight conditions ($R = 0$ unless noted) \\
\midrule
$0$ to $11$ & $7\ []$,\quad $1365\ []$,\quad $279\ [0,12]$,\quad $1495\ [0,4,18,40]$ \\
$11$ to $12$ & $1365\ []$,\quad $893\ [0]$,\quad $1297\ [0]$,\quad payment $(1,1)$ tight \\
$12$ to $132$ & $5\ []$,\quad $1365\ []$,\quad $285\ [0,4]$,\quad $829\ [0,4,37]$ \\
\bottomrule
\end{tabular}
\end{table}
\end{appendices}

\end{document}